\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newcommand{\llbracket}{[\![}
\newcommand{\rrbracket}{]\!]}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{Modal $\mu$-Calculus, Beki\'c's Lemma, and Finite Fixed-Point Iteration in Lean~4: Denotational Semantics, Duality, Convergence, and Bisimulation Invariance}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{MuCalculus.lean}, namespace \texttt{MuCalculus}, 1{,}930 lines, 90{,}656 bytes) of the core lattice-theoretic, semantic, algorithmic, and invariance foundations of the modal $\mu$-calculus. Working strictly over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe} code, and no custom axioms---we machine-check: (i)~complete lattices, the Knaster--Tarski least and greatest fixed-point theorems, uniqueness, monotonicity, and the rolling and diagonal identities; (ii)~powerset complete lattices and abstract fixed-point De Morgan duality; (iii)~product complete lattices and Beki\'c's Lemma for both least and greatest simultaneous fixed points (in both elimination orders), reducing mutual recursion on $L_1 \times L_2$ to nested unary fixed points; (iv)~well-scoped De Bruijn syntax and denotational semantics of the positive modal $\mu$-calculus over labeled Kripke transition systems, including monotonicity, unfolding, induction/coinduction principles, and exact syntactic De Morgan negation duality ($\neg \mu X.\,\varphi(X) = \nu X.\,\neg\varphi(\neg X)$); (v)~capture-avoiding variable renaming and parallel substitution yielding a syntactic form of Beki\'c's Lemma for mutually recursive formulas; (vi)~Kleene fixed-point iteration and finite-chain convergence showing stabilization in at most $|S|$ steps on any finite powerset lattice, together with an explicit nested $\nu.\mu$ convergence bound; (vii)~bisimulation invariance of closed modal $\mu$-calculus formulas via equivalence closure over disjoint-union Kripke structures; and (viii)~exact path characterizations of reachability ($\mathrm{EF}$), safety ($\mathrm{AG}$), possible safety ($\mathrm{EG}$), and B\"uchi fairness ($\mathrm{GF} = \nu Y.\,\mu X.\,(p \land \diamond Y) \lor \diamond X$), accompanied by concrete finite witnesses. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (11 using no axioms at all; 1 using \texttt{propext}; 6 using \texttt{propext} and \texttt{Quot.sound}; and 12 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 06A06, 68Q60.\\
\textbf{Keywords:} modal mu-calculus, Knaster--Tarski theorem, Bekic's lemma, Kleene iteration, bisimulation invariance, Buchi fairness, Lean~4 formalization.

\section{Introduction}
The modal $\mu$-calculus of Kozen~\cite{kozen1983} is a highly expressive temporal logic that subsumes CTL, CTL$^*$, LTL, and propositional dynamic logic by enriching basic modal logic with explicit least ($\mu$) and greatest ($\nu$) fixed-point operators. Its metatheory rests on four pillars:
\begin{enumerate}
\item \emph{Order theory:} Knaster--Tarski existence of extremal fixed points~\cite{tarski1955}, complemented by Beki\'c's Lemma~\cite{bekic1984} eliminating simultaneous fixed-point systems in favor of nested unary binders.
\item \emph{Duality and substitution:} Positive (negation normal form) syntax guarantees monotonicity of formula operators, enabling both fixed-point induction/coinduction and De Morgan negation duality exchanging $\mu$ and $\nu$.
\item \emph{Finite convergence:} Over finite state spaces $S$, Kleene's ascending and descending chains stabilize in at most $|S|$ steps, yielding terminating model-checking algorithms~\cite{emersonlei1986}.
\item \emph{Behavioral invariance:} Bisimilar states satisfy the exact same closed $\mu$-calculus formulas, justifying quotient minimization~\cite{bradfieldstirling2007}.
\end{enumerate}

This manuscript documents a single-file, zero-import Lean~4.37.1 formalization (\texttt{MuCalculus.lean}, namespace \texttt{MuCalculus}) verified directly by the Lean~4.37.1 kernel~\cite{moura2021}. The verification transcript and \texttt{\#print axioms} audit of 30 key declarations appear in \texttt{anc/verification.log}. Notice that our core lattice-theoretic proofs, including the Knaster--Tarski theorems, rolling and diagonal identities, and all four forms of Beki\'c's Lemma, are completely axiom-free (requiring neither \texttt{propext}, nor \texttt{Quot.sound}, nor \texttt{Classical.choice}).

\section{Complete Lattices, Knaster--Tarski, and Fixed-Point Duality}
\label{sec:lattices}

We define a typeclass \texttt{CompleteLattice L extends LE L} carrying a partial order (\texttt{le\_refl}, \texttt{le\_trans}, \texttt{le\_antisymm}) together with arbitrary infima \texttt{sInf} and suprema \texttt{sSup} satisfying their universal lower/upper bound laws. From these primitives we derive \texttt{bot}, \texttt{top}, binary \texttt{inf} and \texttt{sup}, and antitonicity/monotonicity of \texttt{sInf} and \texttt{sSup}.

For any endomap $f : L \to L$, we define
\[
\operatorname{lfp}(f) := \bigwedge \{x \in L \mid f(x) \le x\},
\qquad
\operatorname{gfp}(f) := \bigvee \{x \in L \mid x \le f(x)\}.
\]
A predicate $f$ is monotone (\texttt{Monotone f}) if $x \le y \implies f(x) \le f(y)$. We prove:

\begin{theorem}[Knaster--Tarski Fixed-Point Theorems]
Let $L$ be a complete lattice and $f : L \to L$ be monotone.
\begin{enumerate}
\item (\texttt{lfp\_le\_of\_prefix}, \texttt{lfp\_fixed}, \texttt{lfp\_eq\_of\_least\_fixed}) $f(\operatorname{lfp} f) = \operatorname{lfp} f$, and $\operatorname{lfp} f \le x$ for every pre-fixed point $f(x) \le x$; hence $\operatorname{lfp} f$ is the unique least fixed point.
\item (\texttt{le\_gfp\_of\_postfix}, \texttt{gfp\_fixed}, \texttt{gfp\_eq\_of\_greatest\_fixed}) $f(\operatorname{gfp} f) = \operatorname{gfp} f$, and $x \le \operatorname{gfp} f$ for every post-fixed point $x \le f(x)$; hence $\operatorname{gfp} f$ is the unique greatest fixed point.
\item (\texttt{lfp\_le\_gfp}, \texttt{lfp\_mono}, \texttt{gfp\_mono}) $\operatorname{lfp} f \le \operatorname{gfp} f$, and both $\operatorname{lfp}$ and $\operatorname{gfp}$ are monotone under pointwise ordering $f \le g$.
\end{enumerate}
\end{theorem}

We also verify the classical rolling and diagonal identities, each without using any Lean axioms:
\begin{align*}
\operatorname{lfp}(f \circ g) &= f(\operatorname{lfp}(g \circ f)) && (\texttt{lfp\_rolling}), \\
\operatorname{gfp}(f \circ g) &= f(\operatorname{gfp}(g \circ f)) && (\texttt{gfp\_rolling}), \\
\operatorname{lfp}(\lambda x.\, f(x, x)) &= \operatorname{lfp}(\lambda y.\, \operatorname{lfp}(\lambda x.\, f(x, y))) && (\texttt{lfp\_diagonal}), \\
\operatorname{gfp}(\lambda x.\, f(x, x)) &= \operatorname{gfp}(\lambda y.\, \operatorname{gfp}(\lambda x.\, f(x, y))) && (\texttt{gfp\_diagonal}).
\end{align*}

On any type $S$, predicates $S \to \mathrm{Prop}$ form a complete lattice (\texttt{powersetLattice S}) under pointwise implication, universal quantification ($\bigwedge$), and existential quantification ($\bigvee$). Defining predicate complement $\overline{P}(s) := \neg P(s)$ (\texttt{compl}) and the dual operator $f^d(P) := \overline{f(\overline{P})}$ (\texttt{dualOp}), classical double negation gives \texttt{compl\_compl}, \texttt{dualOp\_mono}, \texttt{dualOp\_dualOp}, and exact fixed-point duality:
\[
\overline{\operatorname{lfp}(f)} = \operatorname{gfp}(f^d) \quad (\texttt{compl\_lfp}),
\qquad
\overline{\operatorname{gfp}(f)} = \operatorname{lfp}(f^d) \quad (\texttt{compl\_gfp}).
\]

\section{Product Lattices and Beki\'c's Lemma}
\label{sec:bekic}

Given complete lattices $L_1$ and $L_2$, we equip $L_1 \times L_2$ with the componentwise order, infimum, and supremum (\texttt{prodLattice}). Consider a pair of monotone operators $f : L_1 \times L_2 \to L_1$ and $g : L_1 \times L_2 \to L_2$, forming the simultaneous system $F(x, y) = (f(x, y), g(x, y))$.

\begin{theorem}[Beki\'c's Lemma, \texttt{bekic\_lfp} and \texttt{bekic\_gfp}]
Define the parameterized unary fixed points $y_0(x) := \operatorname{lfp}(\lambda y.\, g(x, y))$ and $y^1(x) := \operatorname{gfp}(\lambda y.\, g(x, y))$. Then $y_0$ and $y^1$ are monotone (\texttt{lfp\_param\_mono}, \texttt{gfp\_param\_mono}), and
\begin{align*}
\operatorname{lfp}(F) &= (x^*, y^*), & x^* &:= \operatorname{lfp}(\lambda x.\, f(x, y_0(x))), & y^* &:= y_0(x^*), \\
\operatorname{gfp}(F) &= (x^+, y^+), & x^+ &:= \operatorname{gfp}(\lambda x.\, f(x, y^1(x))), & y^+ &:= y^1(x^+).
\end{align*}
\end{theorem}

\begin{proof}[Proof outline]
For the least fixed point, let $(a, b) := \operatorname{lfp}(F)$. Because $(x^*, y^*)$ satisfies $f(x^*, y_0(x^*)) \le x^*$ and $g(x^*, y^*) \le y^*$ by \texttt{lfp\_prefix}, it is a pre-fixed point of $F$, giving $\operatorname{lfp}(F) \le (x^*, y^*)$. Conversely, $g(a, b) \le b$ implies $y_0(a) \le b$; monotonicity of $f$ yields $f(a, y_0(a)) \le f(a, b) \le a$, so $x^* \le a$; monotonicity of $y_0$ then gives $y^* = y_0(x^*) \le y_0(a) \le b$. The proof for $\operatorname{gfp}$ is dual, and we also formalize both symmetric elimination orders (\texttt{bekic\_lfp\_symm} and \texttt{bekic\_gfp\_symm}). All four theorems use zero axioms.
\end{proof}

\section{Syntax, Denotational Semantics, and Negation Duality}
\label{sec:semantics}

A labeled Kripke transition system (\texttt{Kripke S Act AP}) consists of a transition relation $\mathrm{step} : \mathrm{Act} \to S \to S \to \mathrm{Prop}$ and a valuation $\mathrm{val} : \mathrm{AP} \to S \to \mathrm{Prop}$. The modal operators
\[
(\diamond_a P)(s) :\iff \exists t,\; s \xrightarrow{a} t \land P(t),
\qquad
(\square_a P)(s) :\iff \forall t,\; s \xrightarrow{a} t \implies P(t)
\]
are monotone (\texttt{diamond\_mono}, \texttt{box\_mono}) and dual under complement (\texttt{compl\_diamond}, \texttt{compl\_box}).

To guarantee syntactic positivity and static variable scoping, formulas are represented in negation normal form using De Bruijn indices (\texttt{Form Act AP n}):
\[
\varphi, \psi ::= p \mid \neg p \mid X_i \mid \top \mid \bot \mid \varphi \land \psi \mid \varphi \lor \psi \mid \diamond_a \varphi \mid \square_a \varphi \mid \mu X.\,\varphi \mid \nu X.\,\varphi,
\]
where $i \in \mathrm{Fin}\,n$ and binders extend the scope from $n$ to $n+1$. An environment $\rho : \mathrm{Env}\,S\,n := \mathrm{Fin}\,n \to (S \to \mathrm{Prop})$ is extended at index~$0$ via \texttt{extendEnv}. The denotational semantics $\llbracket \varphi \rrbracket_M(\rho)$ (\texttt{eval}) interprets $\mu X.\,\varphi$ as $\operatorname{lfp}(\lambda P.\,\llbracket \varphi \rrbracket_M(\rho[0 \mapsto P]))$ and $\nu X.\,\varphi$ as $\operatorname{gfp}(\lambda P.\,\llbracket \varphi \rrbracket_M(\rho[0 \mapsto P]))$.

By structural induction on $\varphi$, we prove:
\begin{itemize}
\item \emph{Monotonicity} (\texttt{eval\_mono}): $\rho_1 \le \rho_2 \implies \llbracket \varphi \rrbracket_M(\rho_1) \le \llbracket \varphi \rrbracket_M(\rho_2)$. Hence every one-variable body operator is monotone (\texttt{eval\_op\_mono}), constructively using only \texttt{propext} and \texttt{Quot.sound}.
\item \emph{Unfolding and (co)induction:} \texttt{eval\_mu\_unfold}, \texttt{eval\_nu\_unfold}, \texttt{eval\_mu\_ind}, and \texttt{eval\_nu\_coind}.
\item \emph{Syntactic De Morgan duality:} \texttt{dual} swaps $p/\neg p$, $\top/\bot$, $\land/\lor$, $\diamond_a/\square_a$, and $\mu/\nu$ while leaving bound variables $X_i$ unchanged. It is an involution (\texttt{dual\_involutive}) and satisfies:
\end{itemize}

\begin{theorem}[De Morgan Negation Duality, \texttt{eval\_dual}]
Writing $\overline{\rho}(i) := \overline{\rho(i)}$ (\texttt{complEnv}), for every formula $\varphi : \mathrm{Form}\,\mathrm{Act}\,\mathrm{AP}\,n$ and environment $\rho : \mathrm{Env}\,S\,n$,
\[
\llbracket \mathrm{dual}(\varphi) \rrbracket_M(\rho) = \overline{\llbracket \varphi \rrbracket_M(\overline{\rho})}.
\]
In particular, $\overline{\llbracket \mu X.\,\varphi \rrbracket_M(\rho)} = \llbracket \nu X.\,\mathrm{dual}(\varphi) \rrbracket_M(\overline{\rho})$ (\texttt{mu\_nu\_duality}), $\overline{\llbracket \nu X.\,\varphi \rrbracket_M(\rho)} = \llbracket \mu X.\,\mathrm{dual}(\varphi) \rrbracket_M(\overline{\rho})$ (\texttt{nu\_mu\_duality}), and for closed formulas ($n = 0$), $\llbracket \mathrm{dual}(\varphi) \rrbracket_M(\rho) = \overline{\llbracket \varphi \rrbracket_M(\rho)}$ (\texttt{eval\_dual\_closed}).
\end{theorem}

\section{Substitution and Syntactic Beki\'c's Lemma}
\label{sec:subst}

We formalize variable renaming (\texttt{rename} with binder lifting \texttt{liftRen}), capture-avoiding parallel substitution (\texttt{subst} with binder lifting \texttt{liftSub}), and single-variable closing substitution (\texttt{subst0}). Both preserve denotational semantics (\texttt{eval\_rename}, \texttt{eval\_subst}, \texttt{eval\_subst0}), requiring only \texttt{propext} and \texttt{Quot.sound}.

Applying \texttt{bekic\_lfp} and \texttt{bekic\_gfp} together with \texttt{eval\_subst} and \texttt{eval\_rename} yields the syntactic Beki\'c theorems (\texttt{bekic\_form\_lfp} and \texttt{bekic\_form\_gfp}): for any $\varphi, \psi : \mathrm{Form}\,\mathrm{Act}\,\mathrm{AP}\,(n+2)$ with variables $X$ (index~$1$) and $Y$ (index~$0$), the simultaneous least fixed point of
\[
X = \varphi(X, Y), \qquad Y = \psi(X, Y)
\]
coincides with the semantics of the nested unary formulas
\[
\varphi^* := \mu X.\,\varphi(X, \mu Y.\,\psi(X, Y)),
\qquad
\psi^* := \mu Y.\,\psi(\varphi^*, Y),
\]
and dually for simultaneous greatest fixed points with $\nu$.

\section{Kleene Iteration and Finite-Chain Convergence}
\label{sec:kleene}

For any endomap $f : L \to L$ on a complete lattice, define the ascending and descending Kleene sequences:
\[
f^0(\bot) = \bot,\;\; f^{k+1}(\bot) = f(f^k(\bot)) \quad (\texttt{iterBot}),
\qquad
f^0(\top) = \top,\;\; f^{k+1}(\top) = f(f^k(\top)) \quad (\texttt{iterTop}).
\]
When $f$ is monotone, \texttt{iterBot} is non-decreasing and bounded by $\operatorname{lfp}(f)$ (\texttt{iterBot\_le\_succ}, \texttt{iterBot\_mono}, \texttt{iterBot\_le\_lfp}), and once $f^{k+1}(\bot) = f^k(\bot)$, the sequence stabilizes forever at $\operatorname{lfp}(f)$ (\texttt{iterBot\_eq\_lfp\_of\_stable}, \texttt{iterBot\_stable\_after}). Dual statements hold for \texttt{iterTop} and $\operatorname{gfp}(f)$. On powerset lattices, complement exchanges the two chains: $\overline{f^k(\bot)} = (f^d)^k(\top)$ (\texttt{compl\_iterBot}).

A finite state space is witnessed by a duplicate-free exhaustive list (\texttt{FiniteEnum S}) of length $|S| = \texttt{E.card}$. Using a classical element counter \texttt{countSat}, any strict inclusion $P \subsetneq Q$ on $S$ strictly increases \texttt{countSat} (\texttt{countSat\_lt\_of\_ne}). Therefore, if $f^{|S|+1}(\bot) \ne f^{|S|}(\bot)$, then every preceding step $j < |S|+1$ must also be strict (\texttt{iterBot\_step\_ne\_of\_later\_ne}), forcing $|S|+1 \le \texttt{countSat}(f^{|S|+1}(\bot)) \le |S|$, a contradiction.

\begin{theorem}[Finite-Chain Kleene Convergence]
Let $E : \mathrm{FiniteEnum}\,S$ with cardinality $|S| = E.\mathrm{card}$, and let $f : (S \to \mathrm{Prop}) \to (S \to \mathrm{Prop})$ be monotone. Then:
\begin{enumerate}
\item (\texttt{kleene\_lfp\_stabilizes}, \texttt{kleene\_lfp\_eq\_iterBot\_card}, \texttt{kleene\_lfp\_eq\_iterBot\_of\_ge}) $f^{|S|+1}(\bot) = f^{|S|}(\bot) = \operatorname{lfp}(f)$, and $f^k(\bot) = \operatorname{lfp}(f)$ for all $k \ge |S|$.
\item (\texttt{kleene\_gfp\_stabilizes}, \texttt{kleene\_gfp\_eq\_iterTop\_card}, \texttt{kleene\_gfp\_eq\_iterTop\_of\_ge}) $f^{|S|+1}(\top) = f^{|S|}(\top) = \operatorname{gfp}(f)$, and $f^k(\top) = \operatorname{gfp}(f)$ for all $k \ge |S|$ (derived by duality via \texttt{compl\_iterBot}).
\item (\texttt{eval\_mu\_finite\_iter}, \texttt{eval\_nu\_finite\_iter}) Every $\mu$- or $\nu$-formula over a finite Kripke structure attains its exact fixed point in at most $|S|$ Kleene iterations.
\item (\texttt{nested\_gfp\_lfp\_finite\_iter}) For any doubly monotone operator $G(X, Y)$ on $S \to \mathrm{Prop}$,
\[
\operatorname{gfp}(\lambda Y.\,\operatorname{lfp}(\lambda X.\,G(X, Y)))
= \operatorname{iterTop}\!\bigl(\lambda Y.\,\operatorname{iterBot}(\lambda X.\,G(X, Y),\,|S|),\,|S|\bigr).
\]
\end{enumerate}
\end{theorem}

\section{Bisimulation Invariance}
\label{sec:bisim}

A relation $R : S_1 \to S_2 \to \mathrm{Prop}$ is a \emph{bisimulation} (\texttt{IsBisimulation M1 M2 R}) if related states satisfy the same atomic propositions and satisfy the standard \emph{forth} and \emph{back} conditions for every action $a \in \mathrm{Act}$. Bisimilarity (\texttt{Bisimilar}) is proved reflexive, symmetric, and transitive (\texttt{bisimilar\_refl}, \texttt{bisimilar\_symm}, \texttt{bisimilar\_trans}).

To prove bisimulation invariance of arbitrary (possibly infinite-branching) $\mu$- and $\nu$-formulas without transfinite ordinals, we proceed in three clean steps:
\begin{enumerate}
\item \emph{Single-structure equivalence bisimulations:} If $R$ is an equivalence relation on $S$ and $f$ is monotone and preserves $R$-invariance (\texttt{Invariant R}), define $P^*(s) := \forall s',\, R(s, s') \implies \operatorname{lfp}(f)(s')$. Then $P^* \le \operatorname{lfp}(f)$, $P^*$ is $R$-invariant, hence $f(P^*)$ is $R$-invariant and $f(P^*) \le f(\operatorname{lfp} f) = \operatorname{lfp} f$, forcing $f(P^*) \le P^*$ and thus $\operatorname{lfp}(f) = P^*$. Therefore $\operatorname{lfp}(f)$ is $R$-invariant (\texttt{lfp\_invariant}); dually, using $P^*(s) := \exists s',\, R(s, s') \land \operatorname{gfp}(f)(s')$, so is $\operatorname{gfp}(f)$ (\texttt{gfp\_invariant}). Structural induction establishes \texttt{eval\_bisim\_equiv\_invariant}.
\item \emph{Disjoint union semantics:} We form \texttt{sumKripke M1 M2} on $S_1 \oplus S_2$ and prove \texttt{eval\_sumKripke}: evaluating any formula over $M_1 \oplus M_2$ in a componentwise environment splits cleanly into \texttt{sumPred} of the separate evaluations on $M_1$ and $M_2$.
\item \emph{Equivalence closure:} We define the inductive equivalence closure \texttt{EqvClos R} and prove (\texttt{isBisimulation\_eqvClos}) that the equivalence closure of any self-bisimulation is again a bisimulation (with \emph{forth} and \emph{back} proved simultaneously to handle symmetry).
\end{enumerate}

\begin{theorem}[Bisimulation Invariance, \texttt{bisimilar\_eval\_iff}]
For any Kripke structures $M_1, M_2$, states $s_1 \in S_1$, $s_2 \in S_2$ with $\mathrm{Bisimilar}\,M_1\,M_2\,s_1\,s_2$, and any closed modal $\mu$-calculus formula $\varphi : \mathrm{Form}\,\mathrm{Act}\,\mathrm{AP}\,0$,
\[
\llbracket \varphi \rrbracket_{M_1}(\emptyset)(s_1) \iff \llbracket \varphi \rrbracket_{M_2}(\emptyset)(s_2).
\]
\end{theorem}

\section{Temporal Properties, B\"uchi Fairness, and Concrete Witnesses}
\label{sec:temporal}

For unlabeled Kripke structures (\texttt{Act = Unit}), we define the canonical temporal formulas:
\begin{align*}
\mathrm{EF}\,p &:= \mu X.\, p \lor \diamond X, &
\mathrm{AG}\,p &:= \nu X.\, p \land \square X, \\
\mathrm{EG}\,p &:= \nu X.\, p \land \diamond X, &
\mathrm{BuchiExists}\,p &:= \nu Y.\,\mu X.\,(p \land \diamond Y) \lor \diamond X.
\end{align*}
De Morgan duality immediately yields $\overline{\llbracket \mathrm{EF}\,p \rrbracket_M(\emptyset)} = \llbracket \nu X.\,\neg p \land \square X \rrbracket_M(\emptyset)$ (\texttt{dual\_EF\_eq\_AG\_neg}). Defining finite paths (\texttt{ReachesIn}) and infinite paths (\texttt{IsPath}), we prove exact semantic characterizations:
\begin{itemize}
\item \texttt{eval\_EF\_iff}: $s \models \mathrm{EF}\,p \iff \exists k, t,\; \mathrm{ReachesIn}\,M\,k\,s\,t \land M.\mathrm{val}\,p\,t$.
\item \texttt{eval\_AG\_iff}: $s \models \mathrm{AG}\,p \iff \forall k, t,\; \mathrm{ReachesIn}\,M\,k\,s\,t \implies M.\mathrm{val}\,p\,t$.
\item \texttt{eval\_EG\_iff}: $s \models \mathrm{EG}\,p \iff \exists \sigma,\; \sigma(0) = s \land \mathrm{IsPath}\,M\,\sigma \land \forall t,\; M.\mathrm{val}\,p\,(\sigma(t))$.
\item \texttt{eval\_buchi\_exists\_iff}: $s \models \mathrm{BuchiExists}\,p \iff \exists \sigma,\; \sigma(0) = s \land \mathrm{IsPath}\,M\,\sigma \land \forall t,\; \exists t' \ge t,\; M.\mathrm{val}\,p\,(\sigma(t'))$.
\end{itemize}
In the forward direction of \texttt{eval\_buchi\_exists\_iff}, an inner $\mu$-induction (\texttt{buchi\_one\_segment}) extracts a positive-length finite path visiting $p$ and terminating back inside the outer $\nu$-set; iterating this step via choice and flattening consecutive segments yields an infinite path visiting $p$ infinitely often. In the reverse direction, the path image $Q(u) := \exists t,\, \sigma(t) = u$ is shown to be a post-fixed point of the outer $\nu$-operator by induction on the distance $t' - t$ to the next visit to $p$.

Finally, we instantiate the theory on concrete finite models:
\begin{itemize}
\item On the 3-state lasso \texttt{demoKripke} ($0 \to 1 \to 2 \to 1$, with $\mathrm{safe}$ everywhere and $\mathrm{accept}$ at state~$2$), we prove \texttt{demo\_EF\_accept}, \texttt{demo\_AG\_safe}, \texttt{demo\_buchi\_accept}, the finite-iteration equality \texttt{demo\_EF\_iter3} (via \texttt{fin3Enum}), and a concrete instance of syntactic Beki\'c's Lemma (\texttt{demo\_bekic\_mutual\_reach}).
\item Between the 2-cycle \texttt{twoCycleKripke} ($0 \to 1 \to 0$) and the 1-state self-loop quotient \texttt{quotientKripke} ($0 \to 0$), we prove \texttt{twoCycle\_bisimilar\_quotient} and deduce \texttt{twoCycle\_eq\_quotient\_formulas}: every closed modal $\mu$-calculus formula evaluates identically on both systems.
\end{itemize}

\section{Verification and Axiom Audit}
\label{sec:verification}

The file \texttt{MuCalculus.lean} (1{,}930 lines, 90{,}656 bytes) contains zero imports and zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe}. It compiles under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0 and zero warnings or errors. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} output recorded in \texttt{anc/verification.log} (UTC timestamp \texttt{2026-12-27T02:59:36Z}) for all 30 audited declarations.

\begin{table}[ht]
\centering
\caption{Axiom audit of 30 key declarations in \texttt{MuCalculus.lean} (\texttt{anc/verification.log}). Abbreviations: \texttt{PE} = \texttt{propext}, \texttt{CC} = \texttt{Classical.choice}, \texttt{QS} = \texttt{Quot.sound}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Declaration (\texttt{MuCalculus.*}) & Axioms & Declaration (\texttt{MuCalculus.*}) & Axioms \\
\midrule
\texttt{lfp\_fixed} & none & \texttt{eval\_dual} & \texttt{PE, CC, QS} \\
\texttt{gfp\_fixed} & none & \texttt{mu\_nu\_duality} & \texttt{PE, CC, QS} \\
\texttt{lfp\_le\_gfp} & none & \texttt{nu\_mu\_duality} & \texttt{PE, CC, QS} \\
\texttt{lfp\_rolling} & none & \texttt{eval\_subst} & \texttt{PE, QS} \\
\texttt{gfp\_rolling} & none & \texttt{bekic\_form\_lfp} & \texttt{PE, QS} \\
\texttt{lfp\_diagonal} & none & \texttt{bekic\_form\_gfp} & \texttt{PE, QS} \\
\texttt{gfp\_diagonal} & none & \texttt{kleene\_lfp\_eq\_iterBot\_card} & \texttt{PE, CC, QS} \\
\texttt{compl\_lfp} & \texttt{PE, CC, QS} & \texttt{kleene\_gfp\_eq\_iterTop\_card} & \texttt{PE, CC, QS} \\
\texttt{compl\_gfp} & \texttt{PE, CC, QS} & \texttt{nested\_gfp\_lfp\_finite\_iter} & \texttt{PE, CC, QS} \\
\texttt{bekic\_lfp} & none & \texttt{bisimilar\_eval\_iff} & \texttt{PE, CC, QS} \\
\texttt{bekic\_lfp\_symm} & none & \texttt{eval\_EF\_iff} & \texttt{PE, QS} \\
\texttt{bekic\_gfp} & none & \texttt{eval\_AG\_iff} & \texttt{PE, QS} \\
\texttt{bekic\_gfp\_symm} & none & \texttt{eval\_EG\_iff} & \texttt{PE, CC, QS} \\
\texttt{eval\_mono} & \texttt{PE, QS} & \texttt{eval\_buchi\_exists\_iff} & \texttt{PE, CC, QS} \\
\texttt{dual\_involutive} & \texttt{PE} & \texttt{demo\_buchi\_accept} & \texttt{PE, CC, QS} \\
\bottomrule
\end{tabular}
\end{table}

In total, out of 30 audited declarations, 11 depend on no axioms at all, 1 depends solely on \texttt{propext}, 6 depend only on \texttt{propext} and \texttt{Quot.sound}, and 12 depend on the standard classical triple \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\section*{AI Disclosure and Authorship Statement}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{MuCalculus.lean}) were generated by Google's Gemini (Antigravity) AI system and mechanically verified by the Lean~4.37.1 theorem prover (Lean FRO). No human author is claimed (\texttt{authorshipMode: no-human-author-claimed}; \texttt{humanUnderstanding: none}); Jaden Wong acts solely as the submitting contributor and sponsor. Every formal claim stated in this paper is directly backed by the Lean~4.37.1 kernel check and the \texttt{\#print axioms} transcript in \texttt{anc/verification.log}.

\end{document}